\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={A Uniform Information Frontier for Coordination Games},pdfauthor={Tohid Atashbar}]{hyperref}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\DeclareTextCommandDefault{\textsection}{\ensuremath{\mathsection}}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newcommand{\TC}{\operatorname{TC}}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}

\title{A Uniform Information Frontier for Coordination Games}
\author{Tohid Atashbar\thanks{The views expressed in this paper are those of the author and do not necessarily
represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version v1.0, 11 December 2026}

\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
\noindent An information designer wishes to induce a prescribed distribution of adopters in the least equilibrium of a coordination game. We give a finite convex program for the joint cost of hidden randomness and actual dependence among private messages in each payoff state. Its additive error is bounded by a function of the numbers of players and states alone, independent of the prior, payoffs, and distance to infeasibility. The program has one cutoff across states: early and late types must both have their adoption incentives funded. Its matching construction shares binary digits of private activation ranks at the precision needed for each adjacent pair. The result allows interactive incentives in every state and exact state-by-state targets, and survives free public disclosure when costs are measured conditional on the disclosure. With explicit rational payoff tables, the program's uniform budget excess at any rational budget vector can be evaluated with additional additive error \(O(n\log(n+1))\) for \(n\) players, together with a certified feasible midpoint array, in time polynomial in the length of the table, which grows exponentially with \(n\). With succinct additive gains, by contrast, deciding whether the dependence cost is zero is strongly NP-hard even when exact implementation is guaranteed and public disclosure is free.
\end{abstract}



\section{Introduction}
A planner can sometimes obtain a desired adoption outcome by correlating private messages \cite{KG,MOT}. The question is how much dependence is necessary, and whether it can be exchanged for a larger hidden-randomness budget. Existing feasibility conditions \cite{MOT,AtFinite} and rare-state asymptotics \cite{AtPrivate,AtHidden} do not answer this question uniformly. Two games with nearly identical parameters can require very different amounts of dependence if one is close to an incentive boundary. The problem is particularly acute when the role ordering that generates good-state incentive credit is the reverse of the ordering it must support elsewhere.

We obtain a finite-dimensional answer without fixing a regime in which the prior, gains or strict feasibility slack vanish. An experiment determines an order of activation for each realized message profile. At any cutoff in this order, the types that have already activated must be funded, as must the types that activate later. We take one cutoff in each state on the \emph{same} activation axis, jointly accounting for the gains. The mass of a gap between adjacent actors then prices how precisely their private ranks have to agree. A convex program selects the orders and these gaps. Its lower and upper bounds differ by at most \(O(n^2\log(n+1)+n\log(m+1))\) bits per coordinate, for \(n\) actors and \(m\) states (Theorem~\ref{thm:frontier}); logarithms are to base~2 throughout. The proof does not bound alphabet size; arbitrarily small margins can require very fine labels without raising the entropy bound.

In the construction, each player sees an integer approximating its private rank. Conditional on an order, the marginal ranks in the two halves of the axis reproduce the program's incentive rows. Adjacent actors share enough initial binary digits to maintain their required order. Reusing some of those digits across separate groups decreases the entropy of the hidden seed while increasing actual dependence. This permits the program to price the two resources jointly, rather than one at a time.

The convex program appears to require one variable for each permutation of an adoption set. For explicitly tabulated rational payoffs, a pricing algorithm instead searches a subset lattice. At a given rational budget vector it evaluates the program's uniform budget excess, in time polynomial in the length of the table, and returns a feasible midpoint certificate (Theorem~\ref{thm:explicit-additive}). Its additional error is \(O(n\log(n+1))\) bits; it does not require the prior or the strict incentive margin to be bounded away from zero. A separate lower bound concerns succinct input: even when gains are sums of pairwise effects and the target is known to be feasible, distinguishing zero conditional dependence from a strictly positive inverse-polynomial cost is strongly NP-hard (Theorem~\ref{thm:succinct-zero}). The lower bound is a fine-accuracy distinction for the succinct input, not a hardness result for the additive guarantee on explicit tables.

\paragraph{Related work.}
Morris, Oyama and Takahashi \cite{MOT} characterize the closure of the set of smallest-equilibrium implementable outcomes by consistency, obedience and sequential obedience (their Theorem~1), building on the Bayes correlated equilibrium characterization of partial implementation \cite{BM}. Their Theorem~A.1 shows that strict sequential obedience and obedience are necessary for exact implementation, and sufficient together with a positive all-high atom at a dominance state; their Supplemental Appendix~B.2.6 (Proposition~B.6) relaxes the dominance state to a sequence of states, and Appendix~B.2.7 shows that the atom cannot simply be dropped. Conditions~1 and~2 of Theorem~\ref{thm:feasibility} are their strict sequential obedience and their obedience for the low action; condition~3 replaces the dominance-state atoms by a reachability closure over the target's own atoms. The companion text \cite{AtFinite} gives a polynomial-time test for the same set of exactly implementable laws without a common dominance state; Theorem~\ref{thm:feasibility} states that set by three explicit conditions. Morris, Oyama and Takahashi also give a dual form of sequential obedience: for every nonnegative weighting of players, the expected weighted sum of gains along the best ordering is nonnegative (their Proposition~A.1). Our pricing step in Section~\ref{sec:explicit-computation} evaluates ordered path sums of this kind on the subset lattice. Mathevet, Perego and Taneva \cite{MPT} study information design in games under general, including adversarial, equilibrium selection, and Li, Song and Zhao \cite{LSZ} characterize optimal finite-signal policies under adversarial selection in a regime-change model. Our ordered modes arise from the same strict activation process, but the objective is the resource cost of implementing an outcome, not feasibility alone. Rubinstein \cite{Rubinstein} gives a benchmark for the role of higher-order information in coordination. Private activation ranks are close to the rank-uncertainty schemes of Halac, Lipnowski and Rappoport \cite{HLR}, and the uniform shift used in Section~\ref{sec:examples} is a finite uniform construction of the kind described in \cite[Supplemental Appendix~B.2.4]{MOT}.

This text belongs to a series. Companion texts by the same author bound the number of private messages needed for implementation \cite{AtRate,AtCapacity}, decide exact and approximate implementability with finitely many messages \cite{AtFinite}, and price expected message length \cite{AtExpected}. Two further companion texts derive sharp prices for dependence \cite{AtPrivate} and for hidden randomness \cite{AtHidden} in submodular classes and as the favorable state becomes rare; the second also describes a joint frontier between the two resources and a finite program for the leading region in nonpotential games. Those results concern leading terms as the favorable prior tends to zero. The present program applies at a fixed prior, with an error that does not depend on the prior, including interactive gains in all states and payoff tables varying with the prior. It does not replace the shorter formulas those regimes allow.

The two hidden costs correspond to one-shot common entropy \cite{KLE} and the mutual-information criterion of Wyner \cite{Wyner}, respectively, for a fixed label law. Total correlation is Watanabe's multivariate dependence measure \cite{Wat}; with more than two players the mutual-information cost is the multivariate form of Wyner's quantity \cite{LXC}. Both costs bound from above the common information of G\'acs and K\"orner \cite{GK}, the entropy of the largest common function of the labels. For a fixed joint law, Wyner's common information and the common entropy are NP-hard to compute \cite{BV}. Our hardness result is of a different kind: the designer chooses the law subject to incentive constraints, and the question is whether some implementation has zero dependence. Coordination capacity \cite{CPC} also concerns synthesizing a given law; here a designer chooses the law subject to adoption incentives. Costs on the designer's information structure appear in costly persuasion \cite{GK14}, with a single receiver and no cost on correlation. Taneva \cite{Taneva} derives designer-optimal information structures in finite games under the designer-preferred (Bayes correlated) equilibrium, and shows in a symmetric two-state example that conditionally independent private signals are never strictly optimal. Our lower bound asks instead whether zero dependence can achieve a specified outcome in the least equilibrium. The optimization prices dependence among players' private signals, not information about the payoff state in a single communication channel, as in \cite{LT}.

Algorithmic work on persuasion with private signals solves the designer's linear program through its dual with a pricing oracle \cite{DX}, and shows hardness of approximating the designer's value with private signals and submodular objectives \cite{BB} or with public signals \cite{DX,Xu}. These models have no payoff externalities among receivers and no cost of dependence. Our pricing scheme follows the same dual route for a coordination game with least-equilibrium selection: the ellipsoid method with an approximate pricing oracle and termination on the collected columns \cite{GLS,Jansen,PR,JLB}, with a dynamic program over the subset lattice in the manner of Held and Karp \cite{HK}. Our hardness result concerns whether dependence can be zero, not the designer's value. Under a convex potential and a convex objective, Morris, Oyama and Takahashi show that perfect coordination is optimal (their Theorem~2). Farhadi and Chli \cite{FC} turn this into an explicit threshold rule for a symmetric potential game with a dominance state. The rule sorts states by a score and runs in \(O(m\log m)\) time, and they note that the general linear program over orderings becomes intractable as the number of players grows. Our algorithm instead prices arbitrary feasible statewise targets in general supermodular games given by explicit tables, without a potential or a dominance state, and its objective is the cost of hidden randomness and dependence rather than welfare.

\paragraph{What is from earlier work and what is new.}
Theorem~\ref{thm:feasibility} is not new in substance: it restates in three conditions the set of exactly implementable laws characterized by \cite{MOT} with a dominance state or a sequence of them, and by \cite{AtFinite} in general. We prove it because its construction is the one used for the upper half of Theorem~\ref{thm:frontier}. The algorithm of Theorem~\ref{thm:explicit-additive} assembles known tools (the dual form of sequential obedience, a dynamic program over subsets, and the ellipsoid method with collected columns) for a different objective; the pricing estimate \eqref{eq:priced-order-proxy} for one order and the rounding scheme are ours. The uniform program of Theorem~\ref{thm:frontier} with its digit-sharing construction (the reuse of keys across separate groups in Lemma~\ref{lem:digits} is the one-shot form of the digit reuse in \cite{AtHidden}), the additive evaluation of Theorem~\ref{thm:explicit-additive} for the resource objective, and the hardness of the zero-dependence endpoint in Theorem~\ref{thm:succinct-zero} are new here.

\section{Model and finite programs}\label{sec:model}
There are \(n\) actors, state set \(\Theta\) with \(m\) states and positive prior masses \(p_\theta\), and actions low and high. The gain \(d_i^\theta(S)\) from high for \(i\), given high rivals \(S\), is nondecreasing under set inclusion, and \(W\ge1\) bounds every \(|d_i^\theta(S)|\). The designer chooses finite private labels \(T=(T_i)\), possibly with a finite public message \(Q\). In state \(\theta\) the private draws are product conditional on a hidden latent seed \(Z\) and on any public message. The seed distribution may depend on the state. This places no restriction if the seed budget is unbounded.

The outcome is the least Bayes--Nash equilibrium. Begin with all types low and repeatedly activate a type with strictly positive gain. Since gains are increasing, the resulting profile is the least equilibrium: every activation is forced in all equilibria, and at termination inactive types weakly prefer low. Strict batches can be serialized, since a type activated in a batch still has positive gain when other types of the same batch are placed before it. The target is an exact conditional distribution \(\nu_\theta(A)\) of the final high set \(A\) in each state. An \emph{implementation} of \(\nu\) is a design whose least-equilibrium high set has law \(\nu_\theta\) in every state \(\theta\), and \(\nu\) is \emph{exactly feasible} if it has an implementation. Write \(N^+\) for the set of actors who are high with positive target probability. We charge total correlation \cite{Wat}
\[
 C_\theta=\sum_i H(T_i\mid\theta)-H(T\mid\theta)
\]
and either seed entropy \(h_\theta=H(Z\mid\theta)\) with a discrete seed, or informative bits \(h_\theta=I(Z;T\mid\theta)\), allowing any regular latent space. We also consider the corresponding costs conditional on \(Q\) and averaged within each state. Resources are charged per state; they may equivalently be aggregated by fixed nonnegative weights. An injective state-conditional relabeling is immaterial.

A mode \(\mu=(A,\pi)\) is an adopted set and a permutation of that set. Its ordered gain vector \(v_i^\theta(\mu)\) equals \(d_i^\theta(S)\) for actor \(i\in A\) with predecessor set \(S\) in the order, and is zero if \(i\notin A\). Choose mode weights \(w^\theta_\mu\ge0\) with \(\sum_\pi w^\theta_{A,\pi}=\nu_\theta(A)\), and cutoff masses
\[
 w^\theta_\mu\ge x^\theta_{\mu,1}\ge\cdots\ge x^\theta_{\mu,|A|}\ge0 .
\]
For the empty adopted set there are no cutoff masses. We call \((w,x)\) a \emph{mode array} for \(\nu\). Define the ordered total and early gain masses
\[
 V_i^\theta=\sum_\mu w^\theta_\mu v_i^\theta(\mu),\qquad
 P_i^\theta=\sum_{\mu:i\in A} v_i^\theta(\mu)x^\theta_{\mu,\operatorname{pos}_\pi(i)} .
\]
The \emph{midpoint constraints} are
\begin{equation}
 \sum_\theta p_\theta P_i^\theta\ge0,\qquad
 \sum_\theta p_\theta(V_i^\theta-P_i^\theta)\ge0
 \quad(i=1,\ldots,n).                                    \label{eq:mid}
\end{equation}
The two signs are across states; requiring them state by state would give the wrong answer (Section~\ref{sec:examples}).

For an adjacent edge \(e=(\mu,k)\) in mode \(\mu=(A,\pi)\), with \(1\le k<|A|\), joining the actors in positions \(k\) and \(k+1\) of \(\pi\), set \(\delta_e=x_{\mu,k}-x_{\mu,k+1}\) and \(u_e=w_\mu\log_2(w_\mu/\delta_e)\), suppressing state indices. The value is zero at \(w_\mu=\delta_e=0\), and \(+\infty\) at \(\delta_e=0<w_\mu\). Let \(U_i=\max_{e\ni i}u_e\) (zero for no incident edge), \(U=\max_e u_e\), \(D=\sum_e u_e\) and \(S=\sum_i U_i\) separately in each mode and state. Add allocations \(a_\mu,c_\mu\) with
\begin{equation}
 a_\mu\ge U,\qquad c_\mu\ge D,\qquad a_\mu+c_\mu\ge S,\qquad
 h_\theta\ge\sum_\mu a_\mu,\quad C_\theta\ge\sum_\mu c_\mu .
 \label{eq:epi}
\end{equation}
Empty maxima are zero. All functions here are convex: \((w,\delta)\mapsto w\log_2(w/\delta)\) is the perspective of \(-\log_2\) and hence jointly convex, \(\delta_e\) is linear in the cutoff masses, and maxima and sums preserve convexity. This defines an upward region of budgets. The mode arrays can be enumerated (there are at most \(e\,n!\) modes in each state), and the epigraph has a finite exponential-cone representation. No polynomial-size compression for this general entropy program is assumed.

The following elementary fact is used several times.

\begin{lemma}[Path forests]\label{lem:forest}
Let nonnegative numbers \(u_e\) be given on the edges of a forest, and put \(U=\max_eu_e\), \(D=\sum_eu_e\) and \(S=\sum_i\max_{e\ni i}u_e\), the last sum over vertices incident to at least one edge. For \(t\ge0\) let \(b(t)\) be the number of connected components with at least one edge of the subgraph formed by the edges with \(u_e>t\). Then \(S-D=\int_0^\infty b(t)\,dt\ge U\). If the \(u_e\) are integers, then \(S-D=\sum_{l\ge1}b_l\), where \(b_l\) is the number of components with at least one edge of the subgraph formed by the edges with \(u_e\ge l\).
\end{lemma}
\begin{proof}
For \(t\ge0\) the edges with \(u_e>t\) form a forest with \(a(t)\) incident vertices, \(e(t)\) edges and \(b(t)\) components with at least one edge; each such component is a tree, so \(a(t)-e(t)=b(t)\). A vertex is incident to an edge with \(u_e>t\) exactly when \(t<\max_{e\ni i}u_e\), so \(\int_0^\infty a(t)\,dt=S\); likewise \(\int_0^\infty e(t)\,dt=D\). Since \(b(t)\ge1\) for \(t<U\), the integral of \(b\) is at least \(U\). For integers, \(a,e,b\) are constant on each interval \([l-1,l)\), where they count the edges with \(u_e\ge l\).
\end{proof}

\begin{theorem}[Uniform joint information frontier]
\label{thm:frontier}
There is an absolute constant \(c\) with the following property. Let \(\nu\) be exactly feasible and let \(E\) denote the additive error
\[
 E=c\bigl(n^2\log_2(n+1)+n\log_2(m+1)\bigr).
\]
First, if an implementation of \(\nu\) has costs \((h_\theta,C_\theta)_\theta\), then \((h_\theta+E,C_\theta+E)_\theta\) satisfies \eqref{eq:mid}--\eqref{eq:epi} for some mode weights, cutoff masses and allocations. Second, if \((h_\theta,C_\theta)_\theta\) satisfies \eqref{eq:mid}--\eqref{eq:epi}, then some implementation of \(\nu\) without public disclosure has costs at most \((h_\theta+E,C_\theta+E)_\theta\) in every state, for seed entropy and informative bits simultaneously. The estimate holds uniformly over payoffs, prior masses, and the distance to infeasibility. It is valid with or without public disclosure, with the costs averaged conditional on disclosure when it is allowed; the matching upper bound needs no public disclosure. For observed total correlation alone omit \(a_\mu\) and the combined constraint; for an uncharged state its resource constraints impose no restriction.
\end{theorem}

The proof is in Section~\ref{sec:proof-frontier}. The upper half uses the construction of Section~\ref{sec:feasibility}, which also proves the exact feasibility test.

\section{Which exact targets can be funded?}\label{sec:feasibility}
\begin{theorem}[Exact feasibility]
\label{thm:feasibility}
An exact target is feasible if and only if the following three conditions hold:
\begin{enumerate}
\item Some mode lottery \(w\), with \(\sum_\pi w^\theta_{A,\pi}=\nu_\theta(A)\) for every \(\theta\) and \(A\), has \(\sum_\theta p_\theta V_i^\theta>0\) for every actor \(i\) who is high with positive target probability.
\item Each actor's pooled low numerator
\[
 \sum_\theta p_\theta\sum_{A\not\ni i}\nu_\theta(A)\,d_i^\theta(A)
\]
is nonpositive.
\item Start with \(R=\varnothing\). Add \(i\) if there is a positive target atom \((\theta,A)\) with \(i\in A\) and \(d_i^\theta(A\cap R)>0\). This closure reaches every actor who is high with positive probability.
\end{enumerate}
No dominance state is required.
\end{theorem}

As said in the introduction, this is a restatement. Conditions~1 and~2 are the strict sequential obedience and the low-action obedience of \cite{MOT}, whose Theorem~A.1 proves their necessity and, with a dominance state, sufficiency. The companion text \cite{AtFinite} decides the same set by a balance equation and forward and backward support tests; its forward test reduces to condition~3, and its backward test holds automatically under condition~1, because a high player's gain is largest as the last mover in each atom.

\subsection{Necessity}
Fix an implementation, possibly with a public message, and serialize the strict activations in each public branch \(q\): there is an order \(\prec_q\) of the high types (pairs of an actor and a label) in which each type has strictly positive gain when exactly the types before it are high. In a realization the high set \(A\) and the order \(\pi\) of its members' types under \(\prec_q\) form its mode, and the realized gain of \(i\in A\) at its turn is \(d_i^\theta\) of its predecessors in \(\pi\), that is, \(v_i^\theta(\mu)\). Let \(w^\theta_\mu\) be the probability of mode \(\mu\) in state \(\theta\). Summing the activation inequalities over the high types of \(i\) gives \(\sum_\theta p_\theta V_i^\theta>0\) when \(i\) is high with positive probability: condition~1. In a realization where \(i\) is low, its rivals that are high at the end are exactly the final high set \(A\not\ni i\), and each low type has a nonpositive gain against the final profile; summing over the low types of \(i\) gives condition~2.

For condition~3, order the actors \(i_1,i_2,\ldots\) by the first strict activation of any of their types, using all branches together (the branches are disjoint events, so their serial orders can be concatenated). When the first type of \(i_j\) activates, its strictly positive gain is an average of realized gains, so some realization \((\theta,t,q)\) of positive probability gives \(i_j\) a positive gain against its active rivals. Those rivals belong to \(R_j=\{i_1,\ldots,i_{j-1}\}\) and to the final high set \(A\) of the realization, which contains \(i_j\); the atom \((\theta,A)\) has positive target probability. By complementarity \(d_{i_j}^\theta(A\cap R_j)>0\). Hence the closure contains \(i_1\), then \(i_2\), and so on, and reaches every actor who is high with positive probability. Public branches cannot relax this pooled closure.

\subsection{A chart with shared digits}
A mode array \((w,x)\) for \(\nu\) is a \emph{strict chart array} if
\begin{enumerate}
\item[(i)] \(\sum_\theta p_\theta P_i^\theta>0\) and \(\sum_\theta p_\theta(V_i^\theta-P_i^\theta)>0\) for every \(i\in N^+\);
\item[(ii)] \(w_\mu/4\le x_{\mu,k}\le3w_\mu/4\) for every mode with \(w_\mu>0\) and every position \(k\);
\item[(iii)] \(\delta_e>0\) for every edge of every mode with \(w_\mu>0\).
\end{enumerate}
For a mode \(\mu=(A,\pi)\) with \(w_\mu>0\) and position \(k\), let \(F_{\mu,k}\) be the distribution function on \([0,1]\) that is linear through
\[
 (0,0),\quad(1/2,x_{\mu,k}/w_\mu),\quad(1,1).
\]
By (ii) its density is \(2x_{\mu,k}/w_\mu\) on \((0,1/2)\) and \(2(1-x_{\mu,k}/w_\mu)\) on \((1/2,1)\), both in \([1/2,3/2]\); hence \(F_{\mu,k}^{-1}\) is \(2\)-Lipschitz.

\paragraph{Separation of adjacent inverse distribution functions.}
Let \(a=x_{\mu,k}/w_\mu\), \(b=x_{\mu,k+1}/w_\mu\) and \(\varepsilon'=a-b=\delta_e/w_\mu>0\) for the edge \(e=(\mu,k)\). Then for every \(u\in(0,1)\)
\begin{equation}
 F_{\mu,k+1}^{-1}(u)-F_{\mu,k}^{-1}(u)\ge\tfrac89\,\varepsilon'\min(u,1-u).
 \label{eq:sep}
\end{equation}
Indeed, for \(u\le b\) the difference is \(u/(2b)-u/(2a)=u\varepsilon'/(2ab)\ge\frac89\varepsilon'u\), since \(ab\le9/16\). For \(u\ge a\), writing \(v=1-u\), it is \(\frac v2\bigl(\frac1{1-a}-\frac1{1-b}\bigr)=\frac{v\varepsilon'}{2(1-a)(1-b)}\ge\frac89\varepsilon'v\). For \(b<u<a\) it is \(\frac{a-u}{2a}+\frac{u-b}{2(1-b)}\ge\frac23\varepsilon'\ge\frac89\varepsilon'\min(u,1-u)\), as \(\min(u,1-u)\le1/2\).

\begin{lemma}[Shared digits]\label{lem:digits}
Let actors \(1,\ldots,r\), \(r\ge2\), form a path with edges \(e_k=\{k,k+1\}\), let integers \(k_e\ge1\) be given, and put \(M=\max_ek_e\), \(D^\circ=\sum_ek_e\) and \(S^\circ=\sum_i\max_{e\ni i}k_e\). For every integer \(s\) with \(M\le s\le S^\circ-D^\circ\) there are independent fair bits \(G_1,\ldots,G_s\) (keys) and, for each actor \(i\), a sequence of digits \(b_{i,1},b_{i,2},\ldots\) such that: (a) for each \(i\) the digits \(b_{i,l}\) are independent fair bits; (b) \(b_{k,l}=b_{k+1,l}\) for \(l\le k_{e_k}\); (c) each \(b_{i,l}\) is a key or a private fair bit of actor \(i\), independent of the keys and of the other actors' private bits; (d) for any functions \(f_i\), the variables \(Y_i=f_i(b_{i,1},b_{i,2},\ldots)\) satisfy \(\TC(Y_1,\ldots,Y_r)\le S^\circ-s\), with equality for the digit sequences themselves.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:forest} we have \(M\le S^\circ-D^\circ\). For \(l=1,\ldots,M\) the edges with \(k_e\ge l\) form a path forest with \(a_l\) incident vertices and \(b_l\ge1\) components, and Lemma~\ref{lem:forest} gives \(\sum_lb_l=S^\circ-D^\circ\), while \(\sum_la_l=S^\circ\). Choose integers \(1\le s_l\le b_l\) with \(\sum_ls_l=s\). At level \(l\) use \(s_l\) new keys and assign them to the \(b_l\) components so that every key is used; every actor of a component takes the component's key as its \(l\)-th digit. All other digits, including all digits at levels above \(M\), are private fair bits. Then (a)--(c) hold, since different levels use different keys and an actor uses at most one key per level. Actor \(i\) uses \(\max_{e\ni i}k_e\) distinct keys, so the key vectors \(K_{(i)}\) of the actors have \(\sum_iH(K_{(i)})=\sum_la_l=S^\circ\), while all \(s\) keys together have entropy \(s\). Total correlation is the relative entropy of the joint law with respect to the product of the marginals; it is unchanged by adjoining the independent private bits and does not increase under the maps \(f_i\). Hence \(\TC(Y)\le\sum_iH(K_{(i)})-s=S^\circ-s\).
\end{proof}

\begin{proposition}[Construction]\label{prop:construction}
Let \(\nu\) satisfy conditions~2 and~3 of Theorem~\ref{thm:feasibility} and let \((w,x)\) be a strict chart array for \(\nu\). For every mode \(\mu\) with \(w_\mu>0\) let integers \(k_e\ge\log_2(4w_\mu/\delta_e)\) be given on its edges, let \(M_\mu,D^\circ_\mu,S^\circ_\mu\) be the quantities of Lemma~\ref{lem:digits} (all zero when \(|A|\le1\)), and let \(s_\mu\) be an integer with \(M_\mu\le s_\mu\le S^\circ_\mu-D^\circ_\mu\). Then \(\nu\) has an implementation without public disclosure whose seed \(Z\) takes finitely many values and which satisfies, in every state \(\theta\),
\[
 H(Z\mid\theta)\le\log_2(e\,n!)+4+\sum_\mu w^\theta_\mu s_\mu,\qquad
 \TC(T\mid\theta)\le(n-1)\bigl(\log_2(e\,n!)+4\bigr)+\sum_\mu w^\theta_\mu(S^\circ_\mu-s_\mu).
\]
\end{proposition}

\begin{proof}
If \(N^+\) is empty, give every actor a single low label; by condition~2 no label has a positive gain, and all costs are zero. Otherwise let \(i_1,\ldots,i_d\) be the order in which the closure of condition~3 adds the actors of \(N^+\), with atoms \((\theta_j,A_j)\), \(\nu_{\theta_j}(A_j)>0\), \(i_j\in A_j\), and \(S_j=A_j\cap\{i_1,\ldots,i_{j-1}\}\), so that \(v_{\min}=\min_jd_{i_j}^{\theta_j}(S_j)>0\). Let \(\eta>0\) be the smallest of the pooled sums in (i). Fix an even integer \(K\), to be taken large, and \(J=\lceil\log_2K\rceil+2\).

\emph{Step A: the main chart.} In state \(\theta\) draw a mode \(\mu=(A,\pi)\) with probability proportional to the masses fixed in Step~B. Draw a band \(\beta\): for \(1\le j<J\) the intervals \(I_{j,-}=[2^{-j-1},2^{-j}]\) and \(I_{j,+}=[1-2^{-j},1-2^{-j-1}]\), and the end bands \(I_{J,-}=(0,2^{-J}]\) and \(I_{J,+}=[1-2^{-J},1)\), each with probability equal to its length. For \(|A|\ge2\) and a band with \(j<J\), draw digits for the actors of \(A\) along the path \(\pi\) as in Lemma~\ref{lem:digits}, with the given \(k_e\) and \(s_\mu\) keys, and let \(U_i=\min I_\beta+|I_\beta|\sum_l b_{i,l}2^{-l}\). In an end band, or for \(|A|=1\), each \(U_i\) is drawn uniformly from \(I_\beta\), independently. Conditional on \(\mu\), each \(U_i\) is uniform on \((0,1)\). The actor in position \(k\) gets the rank \(t_i=F_{\mu,k}^{-1}(U_i)\) and the label
\[
 T_i=\lfloor Kt_i\rfloor+k\in\{1,\ldots,K+n-1\};
\]
actors outside \(A\) get the pooled low label \(\ell_0\).

The labels of the adopters strictly increase along \(\pi\). For adjacent positions \(k,k+1\) in a band with \(j<J\), the two quantiles share their first \(k_e\) digits, so \(|U_{k+1}-U_k|\le|I_\beta|2^{-k_e}\le|I_\beta|\varepsilon'/4\), and \(\min(U_k,1-U_k)\ge|I_\beta|\). By \eqref{eq:sep} and the Lipschitz bound, \(t_{k+1}-t_k\ge\frac89\varepsilon'\min(U_k,1-U_k)-2|U_{k+1}-U_k|\ge\varepsilon'|I_\beta|(\frac89-\frac12)>0\). In the band \(I_{J,-}\) every rank satisfies \(t\le2U\le2^{1-J}<1/K\), and in \(I_{J,+}\) every rank satisfies \(1-t<1/K\); so all adopters share one bin. In each case \(\lfloor Kt_k\rfloor\le\lfloor Kt_{k+1}\rfloor\), and the position offsets make the labels strictly increasing.

\emph{Step B: seed and repair packets.} Choose \(\zeta\in(0,1/4)\) with \(W\zeta/(1-\zeta)\le v_{\min}/4\), and put \(\alpha_j=K^{-1/2}\zeta^{j-1}\) and \(\varrho=2W/(v_{\min}K)\). Let the bulk set be \(\mathcal G=\{\lceil K/8\rceil,\ldots,\lfloor3K/8\rfloor\}\) and the boundary set \(\mathcal B=\{1,\ldots,n-1\}\cup\{K/2+1,\ldots,K/2+n-1\}\cup\{K+1,\ldots,K+n-1\}\), of size at most \(3(n-1)\). Introduce new seed labels \(\sigma_{i_1},\ldots,\sigma_{i_d}\). Every packet mass below is a joint probability \(\Pp(\theta,\text{packet})\); a packet carved from an atom of state \(\theta\) thus has state-conditional mass equal to its mass divided by \(p_\theta\), and its contribution to a gain numerator is its mass times the realized gain, with no further prior weight. The \emph{seed packet} \(\mathcal P_j\) has mass \(\alpha_j\), state \(\theta_j\) and outcome \(A_j\): actor \(i_j\) holds \(\sigma_{i_j}\), each member \(s\) of \(S_j\) holds \(\sigma_s\), each other member of \(A_j\) holds an independent uniform label from \(\mathcal G\), and every actor outside \(A_j\) holds \(\ell_0\). For each \(j\) and each \(L\in\mathcal B\) the \emph{repair packet} \(\mathcal R_{j,L}\) has mass \(\varrho\) and is the same except that \(i_j\) holds \(L\). The packets with state \(\theta\) and outcome \(A\) have total mass \(c_{\theta,A}\); carve it from the atom, by giving each mode \(\mu=(A,\pi)\) the main joint mass \(p_\theta w^\theta_\mu(1-\rho_{\theta,A})\), with \(\rho_{\theta,A}=c_{\theta,A}/(p_\theta\nu_\theta(A))\). The total packet mass is \(\bar\rho=\sum c_{\theta,A}\le2K^{-1/2}+3n^2\varrho\). Take \(K\ge8n\) so large that \(\rho_{\theta,A}\le1/2\) for every carved atom, \(8W\bar\rho\le\eta/2\), and \(3n^2W\varrho<\alpha_dv_{\min}/4\). Main part and packets together give the atom \((\theta,A)\) exactly the joint mass \(p_\theta\nu_\theta(A)\), and every realization has the outcome assigned to it, so it suffices to show that the least equilibrium makes exactly the assigned actors high.

\emph{Step C: gains of the main part.} For an actor \(i\in N^+\) and an integer label \(L\), the main part contributes
\[
 \Gamma_i(L)=\sum_\theta\sum_{\mu\ni i}p_\theta w^\theta_\mu(1-\rho_{\theta,A})\,v_i^\theta(\mu)\,
 \Pp\bigl(T_i=L\mid\mu\bigr)
\]
to the gain of \(L\) when the active rivals are its predecessors in each mode. Each label is a bin of width \(1/K\) shifted by the position, and the rank density is at most \(3/2\), so \(|\Gamma_i(L)|\le3W/(2K)\) for every \(L\). If \(n\le L\le K/2\), the bin lies in \([0,1/2]\) for every position, where the density of \(F_{\mu,k}\) is \(2x_{\mu,k}/w_\mu\); hence
\[
 \Gamma_i(L)=\frac2K\Bigl(\sum_\theta p_\theta P_i^\theta-\sum_{\theta,\mu}p_\theta\rho_{\theta,A}v_i^\theta(\mu)x^\theta_{\mu,\operatorname{pos}_\pi(i)}\Bigr)\ge\frac2K(\eta-W\bar\rho)\ge\frac\eta K .
\]
In the same way \(\Gamma_i(L)\ge\eta/K\) for \(K/2+n\le L\le K\). The remaining labels form \(\mathcal B\).

\emph{Step D: the least equilibrium.} Consider the sequence: \(\sigma_{i_1},\ldots,\sigma_{i_d}\), then the integer labels in increasing order (labels of different actors with the same integer in any order). We show that each label in the sequence that has positive probability has a strictly positive gain when all earlier labels in the sequence are high, whatever the order among labels with the same integer. In the main part labels strictly increase along each mode, and in a packet no other member holds the integer of a seed or boundary label, so two members of a realization share an integer only when both hold bulk labels in a packet, and those realized gains are bounded below by \(-W\) in any case.

The seed label \(\sigma_{i_j}\) occurs in \(\mathcal P_j\), where the high rivals at its turn are exactly the members of \(S_j\), so the realized gain is \(d_{i_j}^{\theta_j}(S_j)\ge v_{\min}\); and in packets \(\mathcal P_k\) and \(\mathcal R_{k,L}\) with \(k>j\), where the realized gain is at least \(-W\). It occurs nowhere else, because \(S_k\) contains only actors added before \(i_k\). Its gain is therefore at least
\[
 \alpha_jv_{\min}-W\sum_{k>j}\alpha_k-3n^2W\varrho\ge\alpha_jv_{\min}-\tfrac14\alpha_jv_{\min}-\tfrac14\alpha_dv_{\min}>0 .
\]
An integer label \(L\) of \(i\) collects \(\Gamma_i(L)\) from the main part, where its active rivals are exactly its predecessors in the mode. If \(L\in\mathcal G\), packets add at most \(W\bar\rho/|\mathcal G|\le8W\bar\rho/K\le\eta/(2K)\) of adverse mass, and its gain is at least \(\eta/(2K)\). If \(L\) is in neither \(\mathcal G\) nor \(\mathcal B\), no packet holds it and its gain is at least \(\eta/K\). If \(L\in\mathcal B\) (disjoint from \(\mathcal G\) for \(K\ge8n\)), the repair packet \(\mathcal R_{j,L}\) with \(i=i_j\) gives it the gain of \(i_j\) against a set that contains the seed holders \(S_j\), at least \(v_{\min}\) by monotonicity, so its gain is at least \(\varrho v_{\min}-3W/(2K)=W/(2K)>0\).

By induction along the sequence, every label in it is high in the least equilibrium: in the least equilibrium all earlier labels are high, and by monotonicity the gain is then strictly positive. Consider the profile in which exactly these labels are high. In every realization the high rivals of an actor holding \(\ell_0\) form the assigned outcome \(A\), and the joint law of state and outcome is \(p_\theta\nu_\theta(A)\); so the gain of \(\ell_0\) is the pooled low numerator of condition~2, which is nonpositive. High labels keep positive gains. This profile is therefore an equilibrium, and it is the least one. Its high set has law \(\nu_\theta\) in every state.

\emph{Step E: costs.} Let the seed be \(Z=(Y,\mu,\beta,G)\), where \(Y\) selects the main part or a packet and \(G\) are the keys of the main chart. Conditional on \((\theta,Z)\) the labels are independent: in the main part each label is a function of the keys and of the actor's private digits, and in a packet the labels are fixed or independent bulk draws. The selector takes at most \(3n^2\) values, and its state-conditional probability \(q_\theta\) of choosing a packet tends to zero as \(K\) grows; take \(K\) so large that \(H(Y\mid\theta)\le1\) in every state. The band has entropy \(\sum_{j<J}(j+1)2^{-j}+J2^{1-J}=3-2^{2-J}\le3\), and the mode at most \(\log_2(e\,n!)\). Since \((1-q_\theta)\Pp(\mu\mid\theta,\text{main})=w^\theta_\mu(1-\rho_{\theta,A})\le w^\theta_\mu\),
\[
 H(Z\mid\theta)\le H(Y\mid\theta)+H(\mu\mid\theta,\text{main})+H(\beta)+\sum_\mu w^\theta_\mu s_\mu
 \le\log_2(e\,n!)+4+\sum_\mu w^\theta_\mu s_\mu .
\]
For any discrete \(X\), \(\TC(T)-\E\,\TC(T\mid X)=\sum_iI(T_i;X)-I(T;X)\le(n-1)H(X)\), because \(I(T;X)\ge\max_iI(T_i;X)\). Apply this to \(X=Y\) and then, on the main part, to \(X=(\mu,\beta)\). Packets have zero conditional total correlation, and on the main part Lemma~\ref{lem:digits} gives \(\TC(T\mid\theta,\mu,\beta)\le S^\circ_\mu-s_\mu\) for bands with \(j<J\) and zero otherwise. This gives the second bound.
\end{proof}

\subsection{Sufficiency}
Assume conditions~1--3 and take the lottery \(w\) of condition~1. Put \(x_{\mu,k}=w_\mu\bigl(\frac12+\gamma\frac{|A|+1-2k}{2|A|}\bigr)\) for \(\mu=(A,\pi)\) with \(A\ne\varnothing\) and \(0<\gamma\le1/2\). At \(\gamma=0\) both pooled sums in (i) equal \(\frac12\sum_\theta p_\theta V_i^\theta>0\); each changes by at most \(W\gamma/2\), so (i) holds for small \(\gamma\), and (ii) and (iii) hold with gaps \(\gamma w_\mu/|A|\). Thus \((w,x)\) is a strict chart array. Proposition~\ref{prop:construction}, with \(k_e=\lceil\log_2(4w_\mu/\delta_e)\rceil\) and \(s_\mu=M_\mu\), gives an implementation. With the necessity part, this proves Theorem~\ref{thm:feasibility}.

\section{Proof of Theorem~\ref{thm:frontier}}\label{sec:proof-frontier}
\subsection{Lower bound: one consistent midpoint}
\begin{lemma}[Rank estimate]\label{lem:rank}
Let \(R\) and \(R'\) be integer random variables with \(R<R'\) almost surely, and let \(0<\varepsilon\le1\) satisfy \(\Pp(R<s\le R')\le\varepsilon\) for every integer \(s\). Then \(I(R;R')\ge\log_2(1/\varepsilon)-5\).
\end{lemma}
\begin{proof}
Let \(F(s)=\Pp(R<s)\), \(F'(s)=\Pp(R'<s)\), \(f(r)=\Pp(R=r)\), \(f'(r)=\Pp(R'=r)\). Since \(R<R'\), we have \(0\le F(s)-F'(s)=\Pp(R<s\le R')\le\varepsilon\) for every \(s\). Let \(J,J'\) be uniform on \([0,1]\), independent of each other and of \((R,R')\), and set \(X=F(R)+Jf(R)\), \(X'=F'(R')+J'f'(R')\). Both are uniform on \([0,1]\). Since \(R'\ge R+1\),
\[
 X'\ge F'(R')\ge F'(R+1)\ge F(R+1)-\varepsilon\ge X-\varepsilon .
\]
As \(\E X'=\E X\), we get \(\E|X'-X|=2\E(X'-X)^-\le2\varepsilon\). Let \(B=\lfloor X/\varepsilon\rfloor\) and \(B'=\lfloor X'/\varepsilon\rfloor\). Every atom of \(B'\) has mass at most \(\varepsilon\), so \(H(B')\ge\log_2(1/\varepsilon)\). The integer \(B'-B\) satisfies \(\E|B'-B|\le\E|X'-X|/\varepsilon+1\le3\). A nonnegative integer with mean at most \(3\) has entropy at most \(4\log_24-3\log_23<3.25\), so \(H(B'-B)\le H(|B'-B|)+1<4.25\). Hence \(I(B;B')\ge H(B')-H(B'-B)\ge\log_2(1/\varepsilon)-5\). Since \(B\) is a function of \((R,J)\) and \(B'\) of \((R',J')\), with independent jitters, data processing gives \(I(R;R')\ge I(B;B')\).
\end{proof}

Fix an implementation of \(\nu\), possibly with a public message \(Q\), with costs \(h_\theta\) (seed entropy or informative bits, conditional on \(Q\)) and \(C_\theta=\TC(T\mid Q,\theta)\). Serialize the strict activations in each branch \(q\) as in the necessity proof; a realization then has a mode \(\mu\), which is a function of \((T,Q)\), and the realized gain of an adopter at its turn is \(v_i^\theta(\mu)\). A \emph{cutoff} \(c\) in branch \(q\) is a position in the serial order \(\prec_q\). Let \(w^{\theta,q}_\mu=\Pp(\mu\mid\theta,q)\) and let \(x^{\theta,q}_{\mu,k}(c)\) be the probability, given \(\theta,q\), of mode \(\mu\) with the type of the actor in position \(k\) among the first \(c\) types. These are cutoff masses. The pooled sum \(\sum_\theta\Pp(\theta\mid q)P_i^{\theta,q}(c)\) equals the sum, over the types of \(i\) among the first \(c\), of their probability times their gain at their turn, which is nonnegative; the same holds for the late part \(V-P\). This applies with the same cutoff in every state of that branch. Given one cutoff \(c_q\) per branch, put \(w^\theta=\sum_q\Pp(q\mid\theta)w^{\theta,q}\) and \(x^\theta=\sum_q\Pp(q\mid\theta)x^{\theta,q}(c_q)\). Since \(p_\theta\Pp(q\mid\theta)=\Pp(q)\Pp(\theta\mid q)\), the pair \((w,x)\) satisfies \eqref{eq:mid}, and \(\sum_\pi w^\theta_{A,\pi}=\nu_\theta(A)\).

\paragraph{One array for all edges.}
Call a triple of a state \(\theta_0\), a mode \(\mu_0\) and an edge \(e_0\) of \(\mu_0\) a target; there are at most \(N_e=m\max(n-1,1)\,e\,n!\) targets. For a target, choose in each branch the cutoff that maximizes the straddle mass \(\delta^{\theta_0,q}_{e_0}(c)=x^{\theta_0,q}_{\mu_0,k}(c)-x^{\theta_0,q}_{\mu_0,k+1}(c)\), and use it in the arrays of the other states as well. Average the resulting arrays over all targets. The average \((w,\bar x)\) satisfies \eqref{eq:mid}, its \(w\) is the actual mode law, and, since every array has nonnegative gaps, each gap satisfies \(\bar\delta_e\ge N_e^{-1}\bar\Delta_e\) with \(\bar\Delta_e=\sum_q\Pp(q\mid\theta)\Delta^q_e\), where \(\Delta^q_e=\max_c\delta^{\theta,q}_e(c)\) is the branch maximum.

Fix \(\theta\), a mode \(\mu\) and its edge \(e\) joining actors \(i\) (position \(k\)) and \(j\) (position \(k+1\)). In a branch with \(w^q=w^{\theta,q}_\mu>0\), let \(R_i<R_j\) be the serial positions of their types, which given \((\mu,\theta,q)\) are functions of \(T_i\) and \(T_j\). Then \(\Pp(R_i<s\le R_j\mid\mu,\theta,q)=\delta^{\theta,q}_e(s-1)/w^q\le\Delta^q_e/w^q\), and Lemma~\ref{lem:rank} gives \(I(T_i;T_j\mid\mu,\theta,q)\ge\log_2(w^q/\Delta^q_e)-5\). (In particular \(\Delta^q_e>0\).) Joint convexity and homogeneity of \((w,\Delta)\mapsto w\log_2(w/\Delta)\) give
\[
 u_e(w,\bar x)\le w_\mu\log_2\frac{w_\mu}{\bar\Delta_e}+w_\mu\log_2N_e
 \le\sum_q\Pp(q\mid\theta)\,w^q\log_2\frac{w^q}{\Delta^q_e}+w_\mu\log_2N_e
 \le w_\mu\bigl(I_e+\varepsilon_0\bigr),
\]
where \(I_e=I(T_i;T_j\mid\mu,Q,\theta)\) and \(\varepsilon_0=5+\log_2N_e\).

\paragraph{From pair informations to the allocations.}
All quantities below are conditional on \((\mu,Q,\theta)\) unless the mode is averaged out. The edges of \(\mu\) form a path, and for a path \(\TC(T)\ge\TC(T_A)\ge\sum_eI_e\), by the chain rule along the path. Hence \(D_\mu\le w_\mu(\TC(T\mid\mu,Q,\theta)+(n-1)\varepsilon_0)\). For a pair, \(I(T_i;T_j)\le I(T_i;Z)+I(T_i;T_j\mid Z)\), and \(I(T_i;T_j\mid Z)\le\TC(T\mid Z,\mu,Q,\theta)=:\varrho_\mu\). Since the private law is product given \((Z,Q,\theta)\), \(\sum_iH(T_i\mid Z,\mu,Q,\theta)\le\sum_iH(T_i\mid Z,Q,\theta)=H(T\mid Z,Q,\theta)\); since \(\mu\) is a function of \((T,Q)\), \(H(T\mid Z,\mu,Q,\theta)=H(T\mid Z,Q,\theta)-H(\mu\mid Z,Q,\theta)\). Hence
\[
 \sum_\mu w_\mu\varrho_\mu=\sum_iH(T_i\mid Z,\mu,Q,\theta)-H(T\mid Z,\mu,Q,\theta)\le H(\mu\mid Z,Q,\theta)\le H(\mu\mid Q,\theta).
\]
Thus \(U_\mu\le w_\mu(I(T;Z\mid\mu,Q,\theta)+\varrho_\mu+\varepsilon_0)\). For \(S_\mu\), choose for each actor its maximizing edge and use the identity \(\sum_iI(T_i;Z)=I(T;Z)+\TC(T)-\TC(T\mid Z)\), so that \(S_\mu\le w_\mu(I(T;Z\mid\mu,Q,\theta)+\TC(T\mid\mu,Q,\theta)+n\varrho_\mu+n\varepsilon_0)\). Finally remove the mode: \(\sum_\mu w_\mu I(T;Z\mid\mu,Q,\theta)\le I(T;Z\mid Q,\theta)\), because \(I(T;Z\mid Q)=I(\mu;Z\mid Q)+I(T;Z\mid\mu,Q)\), and \(\sum_\mu w_\mu\TC(T\mid\mu,Q,\theta)\le\TC(T\mid Q,\theta)+H(\mu\mid Q,\theta)\), by expanding the conditional entropies. With \(H(\mu\mid Q,\theta)\le\log_2(e\,n!)\) and \(I(T;Z\mid Q,\theta)\le h_\theta\) (also when \(h_\theta=H(Z\mid Q,\theta)\)),
\[
 \sum_\mu U_\mu\le h_\theta+E_0,\qquad\sum_\mu D_\mu\le C_\theta+E_0,\qquad\sum_\mu S_\mu\le h_\theta+C_\theta+E_0,
\]
with \(E_0=(n+1)\log_2(e\,n!)+n\varepsilon_0=O(n^2\log_2(n+1)+n\log_2(m+1))\).

We now pass from these bounds to the allocations in \eqref{eq:epi}. By Lemma~\ref{lem:forest}, \(U_\mu\le S_\mu-D_\mu\) in every mode. Fix a state and let \(H^*=\min\{h_\theta+E_0,\sum_\mu(S_\mu-D_\mu)\}\ge\sum_\mu U_\mu\). Choose \(a_\mu\in[U_\mu,S_\mu-D_\mu]\) with \(\sum_\mu a_\mu=H^*\), and put \(c_\mu=S_\mu-a_\mu\ge D_\mu\). Then \(\sum_\mu a_\mu\le h_\theta+E_0\). Also \(\sum_\mu c_\mu=\sum_\mu S_\mu-H^*\le C_\theta+E_0\): if \(H^*=h_\theta+E_0\) this is the bound on \(\sum_\mu S_\mu\), and otherwise \(\sum_\mu c_\mu=\sum_\mu D_\mu\). Thus \((h_\theta+E_0,C_\theta+E_0)\) satisfies \eqref{eq:epi} in every state, with the same array. This proves the first half of Theorem~\ref{thm:frontier}, with or without disclosure, and for observed total correlation alone the bound on \(\sum_\mu D_\mu\) suffices.

\subsection{Upper bound: preserving order with shared digits}
Let \((h_\theta,C_\theta)_\theta\) satisfy \eqref{eq:mid}--\eqref{eq:epi} with a mode array \((w,x)\) and allocations \((a,c)\); in every charged state all \(u_e\) are finite. Since \(\nu\) is exactly feasible, conditions~1--3 of Theorem~\ref{thm:feasibility} hold, and the sufficiency proof gives a strict chart array \((w^{\rm r},x^{\rm r})\); with \(a^{\rm r}_\mu=U^{\rm r}_\mu\) and \(c^{\rm r}_\mu=S^{\rm r}_\mu-U^{\rm r}_\mu\ge D^{\rm r}_\mu\) (Lemma~\ref{lem:forest}), computed from this array, it has finite costs \(h^{\rm r}_\theta,C^{\rm r}_\theta\).

\emph{Step 1: mixing.} Take \(\lambda\in(0,1]\) with \(\lambda(h^{\rm r}_\theta+C^{\rm r}_\theta)\le1\) in every state, and put \((w',x',a',c')=(1-\lambda)(w,x,a,c)+\lambda(w^{\rm r},x^{\rm r},a^{\rm r},c^{\rm r})\). The constraints \eqref{eq:mid} and the mode-weight equations are linear, and \(U,D,S\) are convex in \((w,x)\) mode by mode, so \eqref{eq:epi} holds with \(\sum_\mu a'_\mu\le h_\theta+1\) and \(\sum_\mu c'_\mu\le C_\theta+1\). Both pooled sums in (i) are at least \(\lambda\) times those of the strict array, hence positive, and every mode with \(w'_\mu>0\) in a charged state has positive gaps. In an uncharged state, where some \(u_e\) may be infinite, replace \(x'\) there by \((1-\kappa)x'+\kappa x^\natural\) with \(x^\natural_{\mu,k}=w'_\mu(|A|+1-k)/(|A|+1)\), which has positive gaps; this changes each pooled sum by at most \(\kappa W\), so they stay positive for small \(\kappa>0\), and that state's resource constraints impose nothing.

\emph{Step 2: recentring.} Replace \(x'\) by \(x''=(x'+w'/2)/2\). Then \(x''_{\mu,k}/w'_\mu\in[1/4,3/4]\); each pooled early sum becomes \(\frac12(\sum_\theta p_\theta P'_i+\frac12\sum_\theta p_\theta V'_i)>0\), and likewise for the late sums; and every gap is halved, so \(u''_e=u'_e+w'_\mu\). Thus \((w',x'')\) is a strict chart array, and with \(a''_\mu=a'_\mu+w'_\mu\) and \(c''_\mu=c'_\mu+(|A|-1)w'_\mu\) for modes with an edge (unchanged otherwise) we have \(a''\ge U''\), \(c''\ge D''\) and \(a''+c''\ge S''\), while \(\sum_\mu a''_\mu\le h_\theta+2\) and \(\sum_\mu c''_\mu\le C_\theta+n\).

\emph{Step 3: bit depths and key counts.} For a mode with \(w=w'_\mu>0\) and an edge, put \(k_e=\lceil\log_2(4w/\delta''_e)\rceil\), so that \(\log_2(w/\delta''_e)+2\le k_e<\log_2(w/\delta''_e)+3\). Then \(wM_\mu\le U''_\mu+3w\), \(wD^\circ_\mu\le D''_\mu+3nw\) and \(wS^\circ_\mu\le S''_\mu+3nw\). Let
\[
 s_\mu=\min\bigl\{S^\circ_\mu-D^\circ_\mu,\ \max\{M_\mu,\lceil a''_\mu/w\rceil\}\bigr\}.
\]
Then \(ws_\mu\le\max\{wM_\mu,a''_\mu+w\}\le a''_\mu+3w\). If \(s_\mu=S^\circ_\mu-D^\circ_\mu\), then \(w(S^\circ_\mu-s_\mu)=wD^\circ_\mu\le c''_\mu+3nw\). Otherwise \(s_\mu\ge a''_\mu/w\) and \(w(S^\circ_\mu-s_\mu)\le S''_\mu+3nw-a''_\mu\le c''_\mu+3nw\).

\emph{Step 4: construction.} Proposition~\ref{prop:construction} gives an implementation without public disclosure with
\[
 H(Z\mid\theta)\le h_\theta+\log_2(e\,n!)+9,\qquad
 \TC(T\mid\theta)\le C_\theta+(n-1)\log_2(e\,n!)+8n
\]
in every state. Informative bits are at most seed entropy. For observed total correlation alone take \(s_\mu=S^\circ_\mu-D^\circ_\mu\). This proves the second half of Theorem~\ref{thm:frontier}. No step of the construction truncates a distribution: the end bands keep the seed finite, and the packets are carved from their own target atoms, so every state law is exact.

\section{Examples and computation}\label{sec:examples}
\paragraph{A role reversal at a fixed prior.}
There are two actors and two states \(G,B\) with fixed odds \(r=p_G/p_B>0\), and the target is full adoption in both states. In \(G\), first-mover gains are both 1 and second-mover gains are 3 for actor 1 and 2 for actor 2. In \(B\), for a parameter \(0<\epsilon<1\), \(d_1^B(\varnothing)=-r(3-\epsilon)\), \(d_1^B(\{2\})=1-r(3-\epsilon)\), \(d_2^B(\varnothing)=-1-r(1-\epsilon)\) and \(d_2^B(\{1\})=-r(1-\epsilon)\). So the bad-state costs in order \(1,2\) are \(r(3-\epsilon)\) and \(r(1-\epsilon)\), and reversing the order subtracts 1 from actor 1's cost and adds 1 to actor 2's. Full adoption in both states is strictly feasible. In \(B\) draw \(s\) uniformly from \(\{1,\ldots,K\}\) and give the labels \((s,s+1)\); in \(G\) draw \(s\) uniformly from \(\{0,\ldots,K+1\}\) and give \((s+1,s)\). Labels activate in increasing order. Per unit of \(p_B\), label \(L\) of actor~1 has gain \(r[3/(K+2)-(3-\epsilon)/K]=r(\epsilon(K+2)-6)/(K(K+2))\) when it occurs in both states, and actor~2 has \(r(\epsilon(K+2)-2)/(K(K+2))\); labels that occur only in \(G\) have positive gains. With \(K=\lceil6/\epsilon\rceil\) every label is strict, and \(\TC_B=H(Z\mid B)=\log_2K\le\log_2(1/\epsilon)+3\).

Conversely, let any implementation have costs \(\TC_B\), and take the array of the first half of Theorem~\ref{thm:frontier}, for which \(D_B\le\TC_B+E\) with an absolute \(E\) (here \(n=m=2\)). Let \(u\) be the \(B\)-weight of the order \(2,1\) and \(t\) the \(G\)-weight of the order \(1,2\). Per unit of \(p_B r\), the total ordered gains are \(\epsilon+u/r-2t\) for actor 1 and \(\epsilon-u/r+t\) for actor 2; both are nonnegative by \eqref{eq:mid}, so \(t\le2\epsilon\) and \(u\le3r\epsilon\). Let \(b_1\ge b_2\) be the cutoff masses of the main \(B\) mode (order \(1,2\)) and \(g_2\ge g_1\) those of the main \(G\) mode (order \(2,1\)), indexed by actor. Bounding the minor modes by their weights, the early inequality of actor 1 gives \(0\le-r(3-\epsilon)b_1+u+r(3g_1+t)\), so \(b_1-g_1\le(\epsilon+u/r+t)/3\le2\epsilon\); the late inequality of actor 2 gives \(0\le-r(1-\epsilon)(1-u-b_2)+r(1-t-g_2+2t)\), so \(g_2-b_2\le\epsilon+t+u\le(3+3r)\epsilon\). Hence the main \(B\) gap is \(\delta_B=b_1-b_2\le(b_1-g_1)+(g_2-b_2)\le(5+3r)\epsilon\), and
\[
 \TC_B+E\ge D_B\ge(1-u)\log_2\frac{1-u}{\delta_B}\ge\log_2(1/\epsilon)-O_r(1)
\]
as \(\epsilon\to0\) for fixed \(r\). Replacing interactive \(G\) gains by constants \((3,1)\) instead lets constant labels implement the outcome with zero dependence: with one label per actor, actor 1 and then actor 2 have gain \(p_Br\epsilon>0\). Thus the two-state midpoint constraints are not a cosmetic replacement for an average favorable-state budget, and requiring them state by state would exclude every implementation, since actor 2's bad-state gains are negative in both orders.

\subsection{Additive evaluation for explicit payoff tables}
\label{sec:explicit-computation}

Write \(\mathcal F\) for the upward budget region in
\eqref{eq:mid}--\eqref{eq:epi}, and, for a rational target budget vector \(z\),
write
\[
 \rho(z)=\inf_{y\in\mathcal F}\max_j(y_j-z_j).
\]
All input probabilities and gains in this subsection are rational. The input
includes the full table of gains, not circuits evaluating its entries.

\begin{theorem}[Explicit-table additive algorithm]
\label{thm:explicit-additive}
Given the explicit table, the prior, the target and a rational budget vector
\(z\), there is an algorithm, polynomial in their total binary length (which is
at least \(mn2^{n-1}\)), that tests the exact feasibility
conditions of Theorem~\ref{thm:feasibility}. On a feasible input it returns a
rational midpoint array, with polynomially many positive modes, and certified
rational resource bounds \(\widehat y\) for that array, such that
\[
 \rho(z)\le \max_j(\widehat y_j-z_j)
      \le \rho(z)+O(n\log(n+1)).
\]
It also gives a lower bound within this error of its certified upper bound.
The error is independent of the prior, payoff magnitudes, number of states and
strict incentive margins. The statement allows arbitrary statewise target laws
and simultaneous budgets in all states. It does not assert arbitrary-precision
evaluation in polynomial time or a polynomial alphabet for the resulting
information structure.
\end{theorem}

The guarantee concerns the program region \(\mathcal F\). By
Theorem~\ref{thm:frontier}, the uniform excess of the actual frontier at \(z\)
lies within the larger error of that theorem.

\begin{proof}
\noindent\textbf{Feasibility and a strict reference.}
Check pooled low obedience and context reachability directly. To check the
strict high-gain margin, use a unit path-flow problem on the subset lattice
of each positive target cohort \((\theta,A)\). Its arc adds an actor and
charges that actor's ordered gain. Multiply its contribution to the pooled
gain by \(p_\theta\nu_\theta(A)\). A rational LP maximizes the minimum pooled
gain over ever-adopting actors. Rows of actors who are high with zero target
probability vanish identically and are deleted, together with their
multipliers. This lattice construction uses at most
\(O(m n3^n)\) arcs over all states and cohorts, polynomial in the full table
size. If nobody adopts, the feasible target has the immediate zero-resource
implementation. Otherwise, on a feasible input, decompose a strict LP solution
into polynomially many paths per cohort. Put half of each path's mass at each
endpoint cutoff and mix slightly toward the uniform cutoff distribution on
that path. This gives a rational reference with both pooled half-gain margins
at least \(\eta>0\), and a finite upper bound \(U_0\ge1\) on every resource
coordinate. Both \(\eta\) and \(U_0\) may be taken to have polynomial bit
length: the LP is rational, and smoothing can be inverse proportional to
the gain bound divided by the strict margin.

\noindent\textbf{Pricing one order.}
A column is a cohort, an order, and a distribution \(t=(t_0,\ldots,t_s)\)
over its \(s+1\) cuts, where \(s=|A|\). Given a normalized support price
\(a_\theta,b_\theta\ge0\) for each state's two resources, with
\(\sum_\theta(a_\theta+b_\theta)=1\), let \(\ell_k=-\log_2 t_k\) for
internal cuts. Denote by \(F,M,S\) the sum, maximum, and sum of
actor-adjacent maxima of these \(\ell_k\), respectively. The unit-mass version
of \eqref{eq:epi} gives the scalar charge
\[
 \phi(\ell)=\min(a_\theta,b_\theta)S
       +(b_\theta-a_\theta)_+F+(a_\theta-b_\theta)_+M .
\]
Indeed, \(S-F\ge M\) by Lemma~\ref{lem:forest}: at each precision level the
edges above that level are a union of disjoint nontrivial path components,
and incident vertices outnumber edges by the number of components. The
minimum of \(a_\theta\alpha+b_\theta\gamma\) over \(\{\alpha\ge M,\ \gamma\ge F,\ \alpha+\gamma\ge S\}\)
is therefore attained at \((M,S-M)\) or \((S-F,F)\), which gives the
displayed formula. In particular, \(\phi\) is increasing and coordinatewise
Lipschitz with an absolute constant (at prices normalized by
\(a_\theta+b_\theta=1\), as used below, the constant is one).

For fixed nonnegative multipliers on the two pooled funding rows of each
actor, the linear price \(c_k\) of cut \(k\) on an order is the sum of its
early arc prices \(\alpha\) up through the cut and late arc prices \(\beta\)
after it. Each arc price is the negative of the corresponding multiplier
times its ordered gain and state prior. These ordered path sums are the
objects of the dual form of sequential obedience in
\cite[Proposition~A.1]{MOT}. Set \(c_0^*=\min_k c_k\) on this
order and \(d_k=c_k-c_0^*\). Uniformly over the cut prices,
\begin{equation}
 \min_t \left(\phi(-\log_2 t_{\rm int})+\sum_k t_kc_k\right)
 =
 c_0^*+\phi\bigl((\log_2(1+d_k))_{k\,\mathrm{int}}\bigr)
       +O(s\log(s+1)).
 \label{eq:priced-order-proxy}
\end{equation}
For the lower estimate, the possible reduction in the \(k\)-th log coordinate
is at most \(\log_2(1+t_kd_k)\), and \(x-C\log_2(1+x)\) is bounded below
for any fixed \(C\). For the upper estimate put
\(t_k=1/[s(1+d_k)]\) at each internal cut, and put the remaining mass at a
cheapest cut. This is a rational column; its linear premium is at most one
and its internal logs increase over the proxy by at most \(\log_2 s\).
When \(s\le1\) there is no entropy term.

\noindent\textbf{Pricing all orders without enumerating them.}
Searching over orders by dynamic programming on the lattice of subsets is
the device of Held and Karp \cite{HK}.
Let \(A_\alpha(V)\) be the shortest \(\alpha\)-path to a subset \(V\), and
\(B_\beta(V)\) the shortest \(\beta\)-path from \(V\) to the terminal set.
The reweighted prices on an arc \(V\to V'\) are
\[
 A_\alpha(V)+\alpha_{VV'}-A_\alpha(V')\ge0,\qquad
 \beta_{VV'}+B_\beta(V')-B_\beta(V)\ge0.
\]
If \(c^*=\min_V[A_\alpha(V)+B_\beta(V)]\), the cut price minus \(c^*\)
is the sum of three nonnegative quantities: the node term
\(A_\alpha(V)+B_\beta(V)-c^*\), the reweighted early prefix accumulated
for the chosen order, and its reweighted late suffix. There is a path meeting
\(c^*\), by concatenating the two shortest paths at a minimizing node.
Let \(W\) be any bound on the range of these differences, computed from
absolute arc prices. Applying \eqref{eq:priced-order-proxy} to the path
that meets \(c^*\) shows that a minimizing order's cheapest cut lies within
\(L=O(s\log(1+W)+s\log(s+1)+1)\) of \(c^*\).
Take a rational overestimate of \(L\) using binary lengths.

After each arc, raise each nonnegative accumulator to the next point of the following grid: an arithmetic
grid of spacing \(1/(20s)\) through \(4(L+2)\), and a geometric grid
of ratio \(1+1/(20s)\) thereafter (the \(s=0\) case is trivial).
Each accumulator is monotone in its direction of propagation. Below
\(2(L+2)\) its rounding error is bounded by the sum of the arithmetic
steps; everywhere its rounded value is at most \((1+1/(20s))^s\) times
its true value plus a constant. The grid has polynomially many
rational entries, of polynomial bit length, since its geometric part
extends only to a fixed multiple of the largest cumulative price.

Use both rounded accumulators as node states in the subset lattice, enforcing
the early transition forward and the late transition backward. The early
accumulator starts at zero, and the late accumulator ends at zero. For a
given order both sequences are uniquely determined. Enumerate the integer
part \(q\) of the smallest rounded cut price minus \(c^*\) up to \(L+2\);
retain paths whose rounded cut prices minus \(c^*\) are at least \(q\)
and which hit \([q,q+1)\) at least once. This last check needs one bit.
In the proxy use \(c^*+q\) for the minimum and use the resulting nonnegative
rounded differences \(\tilde d_k\) inside the logs. On a retained path the
rounded minimum is below \(L+3<2(L+2)\); since the node term and the two
reduced accumulators are nonnegative, each is below \(2(L+2)\) at that cut, all
its roundings are arithmetic, and the rounded and true minima differ by at most
\(1/10\). The same holds at every cut whose true difference is below \(2(L+2)\);
there \(d_k-1/10\le\tilde d_k\le d_k+11/10\). At the remaining cuts the true
difference \(X\) from \(c^*\) satisfies \(d_k\ge X-(L+3)\ge X/2-1\), and the
rounded one is at most \(e^{1/20}(X+1/10)\). Hence
\(9/10\le(1+\tilde d_k)/(1+d_k)\le4\) at every internal cut, each log moves by at
most \(2\), and the proxy moves by at most \(2s+1\) on retained paths.
Every true minimizing order is retained
for some \(q\). The sum \(F\) charges individual internal nodes, \(S\)
charges adjacent nodes (with the natural endpoint convention), and \(M\)
needs only a running rounded maximum. The resulting shortest-path calculation
is polynomial in the explicit table and the dual query's binary length.

For a state with positive total support price \(a_\theta+b_\theta\), divide
that state's prices by this total for the oracle and multiply its output
and error back by the total. When both support prices are zero, choose an
exact cheapest cut and smooth it slightly. More generally, within the
bounded multiplier box below use tiny additional uniform smoothing to
make each returned internal mass at least \(\sigma\), where
\(s\sigma\le [100(1+W_{\rm box})m]^{-1}\) for a uniform unscaled cut-price
range bound \(W_{\rm box}\). The added linear error summed over states
is at most a constant; the log charge changes by at most a constant times
\(n[-\log_2(1-s\sigma)]\) at normalized prices. Thus all returned costs
are finite with uniform polynomial-bit bounds, including unpriced
coordinates. Weighting the cohort errors by \(\nu_\theta(A)\) gives
total error \(O(n\log(n+1))\), not this error times the number of states.

\noindent\textbf{Precision and recovery of a certificate.}
The oracle evaluates logs by rational intervals. After writing a positive
rational argument as \(2^ez\), \(1\le z<2\), use
\(\ln z=2\sum_{j\ge0}((z-1)/(z+1))^{2j+1}/(2j+1)\) with its geometric
tail bound, and similarly for \(\ln 2\). Precision \(1/(100n^2)\) in
each final log takes polynomial bit work; the scaling by \(|e|\) is included
in the tail bound. Resource coordinates are rounded upward, which conservatively
satisfies all three resource inequalities of the column. Each returned
column enters the master linear program twice, with the rounded vertices
\((\widehat M,\widehat S-\widehat M)\) and \((\widehat S-\widehat F,\widehat F)\);
both satisfy the three inequalities because the rounded logs are still
nonnegative, so that \(\widehat S-\widehat F\ge\widehat M\) by Lemma~\ref{lem:forest}.

The dual maximizes the affine-price infimum over columns, minus the support
price of the target budget, jointly over normalized support prices and
nonnegative funding multipliers. Convex separation gives this value as
\(\rho(z)\). The strict reference bounds the multiplier sum at an optimum
by \(U_0/\eta\): holding the support price fixed, the reference bound
decreases at rate at least \(\eta\) in the multiplier sum, while zero
multipliers give a dual value of at least minus the support price of
\(z\), as all resource coordinates are nonnegative. The compulsory smoothing
allows one to restrict pricing to uniformly bounded resource slopes,
within the stated additive error. Each oracle query yields an actual
rational column per positive cohort and therefore a valid affine upper
plane on the dual, within the pricing error at that query.

We use a weak ellipsoid test in the manner of Gr\"otschel, Lov\'asz and
Schrijver \cite{GLS}, with an approximate pricing oracle (compare
\cite{Jansen}) and termination on the collected columns as in the
ellipsoid-against-hope method \cite{PR,JLB}, at a proposed dual level
\(\tau\). Keep the strict reference columns and the columns returned by
queries. A plane below \(\tau\) cuts the superlevel set; if no plane is
below it at a query, that query gives a lower bound of \(\tau\) minus the
oracle error. Let \(g_{\rm coll}\) be the dual function of the collected
columns; it is a minimum of finitely many affine functions, \(g_{\rm coll}\)
is at least the dual function, and every cut used a plane \(P\ge g_{\rm coll}\)
with \(P<\tau\) at the centre, so every ellipsoid contains
\(\{g_{\rm coll}\ge\tau\}\cap\mathcal D\), where \(\mathcal D\) is the simplex
of support prices (parametrized by \(2m-1\) coordinates) times the box
\([0,2U_0/\eta]^{2n}\). Because every column has internal masses at least
\(\sigma\) and the reference costs at most \(U_0\), the slopes of
\(g_{\rm coll}\) are bounded by a number \(\Lambda\) of polynomial bit length
fixed in advance. The reference planes give \(|\lambda|_1\le U_0/\eta\) at
every maximizer of \(g_{\rm coll}\). Let \(\mathcal D\) contain the ball of
radius \(r_{\mathcal D}\) around a point \(y_{\mathcal D}\), both of polynomial
bit length. If \(\max_{\mathcal D}g_{\rm coll}\ge\tau+1\), let \(y^*\) be a
maximizer and \(y'=y^*+\kappa(y_{\mathcal D}-y^*)\) with
\(\kappa=1/(4\Lambda\,\mathrm{diam}\,\mathcal D)\). By convexity the ball of
radius \(\kappa r_{\mathcal D}\) around \(y'\) lies in \(\mathcal D\), and on
it \(g_{\rm coll}\ge\tau+1-2\Lambda\kappa\,\mathrm{diam}\,\mathcal D\ge\tau\).
Its volume is a threshold of polynomial bit length, so once the ellipsoid
volume falls below it, \(\max g_{\rm coll}<\tau+1\). This is a polynomial
stopping rule, including for a prior encoded with exponentially small
probabilities.

The finite collected-column primal LP therefore gives a rational certified
upper bound of \(\tau+1\) by LP duality. Bisection between this upper
certificate and the pricing-error lower bound stops with the asserted
additive interval. Merge repeated orders by convexity of the perspective
costs; strict rows, if needed, are obtained by a small mixture with the
reference at constant extra cost. The proof concerns midpoint arrays.
The construction of Proposition~\ref{prop:construction} converts these
arrays into information structures, without a computational alphabet claim.
\end{proof}

The program \texttt{check\_pricing.py} tests the order-selection step of this
proof on one state and one cohort, the full set of \(n=3\) or \(4\) actors, at
multiplier scales \(1\), \(2^{20}\) and \(2^{128}\) and four support-price
pairs, including zero prices. It checks that the dynamic program's
\(c^*\) equals the exhaustive minimum of the cut price over all orders, that
the proxy of the order it returns is within a fixed tolerance of the
exhaustive minimum of the proxy over all orders, and that the explicit column
\(t_k=1/[n(1+d_k)]\) costs at most the proxy plus a fixed tolerance. It works
with natural logarithms, and its tolerances \(8n+2\) and \(4n+2\) are its own
constants, not constants of the text. It compares against the proxy on the
right of \eqref{eq:priced-order-proxy}, not against the true minimum over
cut distributions, so the lower half of that estimate is not tested; and in
its own fixtures the linear price alone decides the order. Its finite-column
fixture checks four hand-made columns for a feasible witness and a column-sum
identity and solves no linear program. It does not test several states or
cohorts, the smoothing, the strict reference, the multiplier bound, the
ellipsoid stopping rule or the bisection.

\section{The zero-dependence endpoint with succinct payoffs}
\label{sec:succinct-zero}
The additive bound in the information frontier does not by itself decide whether independence suffices. We now show that the exact zero endpoint is computationally hard even when a correlated implementation exists and the positive alternative is separated from zero.

\begin{theorem}[Hardness of zero private dependence]\label{thm:succinct-zero}
For binary-action supermodular games specified by lists of additive payoff gains, it is strongly NP-hard to decide whether a prescribed deterministic, state-by-state adoption law can be implemented in the least equilibrium with conditionally independent private signals. This holds with or without free public announcements and under the promise that the target admits an exact correlated implementation. There is an inverse-polynomial gap: in the negative instances, every exact implementation has average bad-state conditional private total correlation, \(N^{-1}\sum_s\E\,\TC(T\mid Q,s)\), above \(\delta^4/(10^6NM)\), an inverse polynomial, even after conditioning on a free public announcement. The reduction uses polynomially bounded integer payoff coefficients after a common clearing of denominators. The affirmative and promised correlated implementations have polynomial-size alphabets.
\end{theorem}

Here \(N\), \(M\), \(\delta\) and the bad states \(s\) are those of the reduction below. The input is the coefficient representation, not the expanded table with one entry for each action profile. The claim distinguishes zero from an inverse-polynomial positive cost. It does not imply hardness of approximation at the dimensions-dependent additive error in the information frontier. Only hardness is claimed, not membership in NP.

\begin{proof}
We reduce unweighted directed Feedback Arc Set \cite{Karp}. In the form we use, the question is whether some linear order of the vertices has at most \(K\) backward arcs. The problem is NP-complete and has no numerical data, so the hardness is strong once our coefficients are polynomially bounded. Let the input have \(N\ge2\) vertices and threshold \(K\). There are \(N\) graph actors and \(N\) disjoint pairs of auxiliary actors. A good state has prior \(1/2\); each of \(N\) bad states has prior \(1/(2N)\). In bad state \(s\), cyclically shift the graph roles among the graph actors, and designate pair \(s\) as its auxiliary pair. The target is all high in the good state, and exactly the graph actors and the designated pair high in each bad state. Let
\[
 M=N+1,\qquad \delta=\frac1{100NM},\qquad
 \eta=\frac{\delta^2}{10^5N^2M},\qquad
 g=\frac{N+K+1/2}{N}.
\]
Good-state gains are constant: \(g\) for a graph actor, \(\eta\) for an auxiliary actor. We describe the bad-state \emph{cost} of switching to high, the negative of its gain. The graph actor in role \(i\) pays
\[
 1+\operatorname{indeg}(i)
 - \#\{j:j\to i,\ j\text{ is high}\}
 -\frac{M}{2}\#\{\text{designated auxiliary actors high}\}.
\]
A designated auxiliary actor pays \(1-2{\bf 1}\{\text{partner high}\}-(1+\delta)q\), where \(q\) is the fraction of graph actors high. All other auxiliary actors pay one. The gains are additive and nondecreasing in opponents' actions. Without the subsidy from the auxiliary pair, every order of the graph actors costs \(N\) plus its number of backward arcs.

\paragraph{Affirmative instances.}
Take an order with at most \(K\) backward arcs, and use its cyclic shifts in the bad states. Let \(c_{is}\) be the unsubsidized cost of graph actor \(i\) at her turn in state \(s\). Each physical actor visits each graph role, so \(\sum_s c_{is}\le N+K\). Give her a distinct label for each bad state, drawn deterministically there. In the good state assign that label probability
\[
 \frac{c_{is}+1/(8N)}{Ng},
\]
putting the remainder on a good-only label. These probabilities sum to at most \((N+K+1/8)/(N+K+1/2)<1\). The indicated orders are strictly funded, with margin \(1/(8N)\) per paid label after normalizing by its bad state's prior. Once the graph actors are high, a designated auxiliary actor pays \(-\delta\) even if its partner is low. Give each auxiliary actor distinct labels for her designated state, the other bad states, and the good state. The prescribed high types activate strictly and the prescribed low types have negative gains. Good-state labels can be drawn independently; bad-state labels are deterministic.

\paragraph{The exact implementation promise.}
Even in a negative instance, each designated pair can activate before the graph actors. In its bad state, let \(S\) be uniform on \(\{1,\dots,L\}\) for \(L=\lceil4/(N\eta)\rceil\), and give the two auxiliary actors labels \((S,S+1)\) or \((S+1,S)\) with equal probability, activated in increasing numerical order. At each interior label the two bad cost contributions cancel; the first label incurs a cost of \(1/(2L)\), weighted by its label probability, and the last receives a benefit of that size. Each auxiliary actor's good-state label puts probability \(1/4\) on the first rank and \(3/(4L)\) on every other rank. The first rank receives good credit \(N\eta/4\ge1/L\) after the same prior normalization; all the other ranks are also strict. The graph actors receive distinct bad-state labels placed after the auxiliary pair and a pure-good label. Once the designated pair is high, its subsidy \(M\) exceeds each graph actor's maximum unsubsidized cost. Other auxiliary actors are on their separate low labels. This is a finite exact implementation for every graph; it does not use an order of the graph.

\paragraph{The negative instances.}
Allow an arbitrary free public signal \(Q\) on a standard Borel space. Write \(P_s\) and \(P_G\) for its laws in bad state \(s\) and the good state. With respect to \(P_s\), let \(L_s\) be the Radon--Nikodym derivative of the absolutely continuous part of \(P_G\). Thus \(\mathbb E_{P_s}L_s\le1\), and the posterior odds of good versus state \(s\) equal \(NL_s\) for \(P_s\)-almost every announcement. The derivative is zero when the branch has no good-state posterior; singular good-state mass has zero \(P_s\)-weight. The deterministic target holds branch by branch in each bad state.

Fix a branch of a bad state and serialize the true strict activation order, including the types of the graph actors and of the designated pair. For a comparison law, take the product of the conditional private marginals in this branch, retaining the same rank and activation status for each label. Let \(v_s(Q)\) be the total variation distance from the true conditional private law to this product. Write \(\tau=\delta^2/100\). Call a bad-state branch exceptional if either \(v_s(Q)>\tau\) or \(N\eta L_s(Q)>\delta^2/32\). If the average conditional total correlation \(\bar I_B=N^{-1}\sum_s \mathbb E_{P_s}\TC(T\mid Q,s)\) is at most \(\tau^2/(100NM)\), the fraction of exceptions, averaging over bad states and announcements, is at most
\[
 \frac{32N\eta}{\delta^2}+\frac{\bar I_B}{2\tau^2}
 <\frac{.006}{NM}.
\]
The first term is Markov's inequality; the second uses Pinsker's inequality, valid with this constant for either nats or bits.

On a nonexceptional branch consider cumulative label masses in the reference product law. Before the mean cumulative graph mass reaches \(1-2\delta\), neither designated auxiliary actor can reach cumulative mass \(\delta/4\). For otherwise consider the first such auxiliary actor, truncating the crossing type only for accounting. Its cost on the product prefix is at least \((\delta/2)(\delta/4)=\delta^2/8\): the graph term leaves a cost of at least \(\delta\), and the partner term removes at most \(\delta/2\). The true strict inequalities fund the same prefix with at most \(\delta^2/32\) of good-state credit. There is no contribution from another bad state, because this auxiliary actor is required low there. Switching joint laws changes the prefix cost by at most \(6\tau\), since its absolute cost is at most three. The resulting upper bound is below \(\delta^2/8\), a contradiction.

In the reference law, graph activations through the threshold-crossing type receive at most \(NM\delta/4\) in total subsidy. Subsequent graph mass sums to at most \(2N\delta\), and its subsidy is at most \(2NM\delta\). The true law changes the total cost comparison by at most \(2NM\tau\). On an exceptional branch simply bound the subsidy by \(NM\). In a negative instance the unsubsidized cost in \emph{every} realized order is at least \(N+K+1\). Hence the expected graph cost, averaging over bad states and announcements, is at least
\[
 N+K+1-\tfrac94 NM\delta-2NM\tau-.006
 > N+K+1/2=Ng.
\]
This contradicts summing the true activation inequalities: \(Ng\) is all the normalized good credit available to graph actors. The argument includes conditional product mechanisms and gives the lower bound \(\bar I_B>\tau^2/(100NM)=\delta^4/(10^6 NM)\) for every exact implementation.

\paragraph{Size and robustness.}
Set \(A=100NM\) and \(D=10^5N^2MA^2\). Multiplying gains by \(D\) clears the denominators \(2N\), \(AN\), \(2\), and \(D\), and all resulting integer gains are polynomially bounded. The affirmative alphabet has at most \(N+1\) graph labels and three labels per auxiliary actor; the promise construction needs at most \(\lceil4D/N\rceil+2\) per auxiliary actor. The following remark is not used in the theorem. Adding sufficiently small strictly positive interaction coefficients to zero slopes first puts an inverse-polynomial neighborhood inside the supermodular class. Then change the gain at each profile of opponents' actions by at most \(\zeta=\eta/10\), staying in the supermodular class. The paid graph margin \(1/(8N)\) loses at most \((N+1)\zeta\). The promise's first and interior labels remain strict, as their good contributions lose at most one tenth of their value and their bad numerator changes by at most \(\zeta/L\). In the negative proof the branch Markov term uses \(N(\eta+\zeta)L_s\); the prefix comparison for the auxiliary pair adds \(\zeta\), and the final cost-versus-credit comparison loses at most \(2N\zeta\). The displayed contradictions remain strict. Thus neither the promise nor the separation rests on a payoff tie.
\end{proof}

The program \texttt{check\_succinct.py} checks the constants of this proof and the graph orders; it does not build the signaling game. It enumerates all orders of three graphs (a five-cycle, two three-cycles sharing a vertex, and a seven-cycle) and confirms that the unsubsidized cost equals \(N\) plus the number of backward arcs; for the affirmative graphs it checks the cyclic-shift sums, the good-state probabilities and the robustness margin; it checks the signed numerators of the auxiliary clock for one modest length, and the scalar inequalities of the promise and the negative-instance argument, the denominator clearing and the perturbation margins for \(N=2,3,5,7,10,50,100\) and \(1000\). For the negative graph it checks only that the minimum number of backward arcs exceeds \(K\); its printed line ``conditional TC \(>\)'' is the constant \(\delta^4/(10^6NM)\) of the theorem evaluated at \(N=5\), not a quantity computed for that instance. That no implementation of a negative instance has smaller total correlation rests on the proof alone.

\subsection{A sketch: large-factor hardness with a circuit representation}
A different succinct-input lower bound may hold for multiplicative approximation. We sketch a reduction indicating that, with high-arity payoff circuits and no public disclosure, even approximating actual finite-prior costs within a fixed factor is NP-hard on feasible inputs. We do not write out every estimate, and we do not state this as a theorem. The reduction uses an independent-set threshold \(l+1\) on a graph with vertex set \(V\) of size \(N\). Add a gate. There are a good and a bad state with odds \(r=p_G/p_B=2^{-100(N+1)^2}\) in every instance, and the target is all actors high in both states. Given the set \(S\) of high rivals, a vertex gains \(-l\) in the bad state if the gate is not in \(S\) and \(N-l\) if it is; the gate gains 0 if \(V\setminus S\) (the vertices still to move, which form the after-set when the gate moves) is independent or has at most \(l\) vertices, and \(-1\) otherwise. All good gains are 1. The circuits are monotone in precedents: the gate condition passes to subsets of \(V\setminus S\). Uniform mixtures of \(l\)-subsets as after-sets make the target feasible at any positive prior.

For the no-instance: the gate's type budget limits invalid order mass to \(r\). The summed vertex final gain limits the mass of valid after-sets smaller than \(l\) to \((N+1)r\), because mean after-set size is at least \(l-r\). On any remaining order every interior prefix is strictly costly in summed vertex gains, with magnitude at least one. The prefix inequalities bound the expected range of all normalized bad ranks by \(O(N^3 r)\): integrate the cutoff bound, charging invalid orders a bounded range. Under a product of these marginals the probability that all ranks lie within twice that range expectation is at most \((O(N^4r))^N\), since each marginal density is at most \(N+1\) after local jitter. The actual probability is at least one half. Relative-entropy data processing then forces total correlation \(\Omega(N^3)\) and both common costs \(\Omega(N^2)\), by the conditional-product entropy identity. These lower bounds concern the private-only design problem.

For the yes-instance, mix a larger independent after-set with small inverse-polynomial probability and compensate with \(l\)-sets so every vertex has a strictly higher after probability than \(l/N\); the compensating marginals are in the hypersimplex, and at most \(N\) base \(l\)-sets suffice. This gives each vertex inverse-polynomial positive mean gain, and the gate always zero. A two-sided geometric common shift of inverse-polynomial slope smooths the order lottery into nonnegative signed per-label gain. Its entropy including the order is \(O(\log N)\). Truncating to an arbitrarily small tail and financing the resulting debts with good-state mass gives a finite private design with \(O(\log N)\) hidden costs and \(O(N\log N)\) total correlation. The normalized-range estimate of the no-instance and the per-label sign stability and truncation debts of the yes-instance are the steps not written out. The reduction allows a high-arity gate; it says nothing about bounded-arity factor graphs or hardness in the explicit-table model.

\section{Scope and programs}\label{sec:scope}
The theorem prices state-conditional dependence, not overall information about the state or the cardinality of an alphabet. Near feasibility boundaries, finite rank precision may have to increase while the information budget remains bounded. The observed and hidden costs are distinct. The same information program is valid with both interactive payoffs and deliberate low actions in any state; exact feasibility uses the contextual reachability condition, not just a pooled surplus test.

Five programs check finite instances in exact rational arithmetic. \texttt{check\_midpoint.py}, \texttt{check\_chart.py} and \texttt{check\_seed.py} check a partial-adoption midpoint, the role-reversal example (a midpoint certificate and a finite design for full adoption) with its constant-gain control, a four-player chart with two shared-key layouts, a shared-bit key count, a seed-and-repair example without a dominance state, and the order enumeration for one instance of the circuit reduction sketched in Section~\ref{sec:succinct-zero}. They check the finite incentive inequalities, the target masses and the activation of every high label of the constructed designs, and they count shared keys. Entropy values are read off these key counts. The reversal gap bound and the constants of the circuit reduction are evaluated from formulas, not derived by the programs; the four-player chart funds its deficient labels from a good-state reserve rather than by the packets of Proposition~\ref{prop:construction}. \texttt{check\_pricing.py} and \texttt{check\_succinct.py} concern Sections~\ref{sec:explicit-computation} and~\ref{sec:succinct-zero} and are described there. No program solves the convex program, implements the ellipsoid method or checks a lower bound; the proofs establish the uniform approximation guarantee, the algorithm and the hardness result.

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, Astra~6.2 (OpenAI) and Claude Fable~5.2 (Anthropic), inside his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the results, their proofs, the first programs and the first draft were obtained mainly with Astra~6.2; Claude Fable~5.2 was used for the separate checks described below and for the corrections that came out of them. The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, Claude Fable~5.2, which checked the arguments separately and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

\textbf{Status of the claims:} Theorems~\ref{thm:frontier}, \ref{thm:feasibility}, \ref{thm:explicit-additive} and~\ref{thm:succinct-zero}, Proposition~\ref{prop:construction}, Lemmas~\ref{lem:forest} to~\ref{lem:rank} and the role-reversal example of Section~\ref{sec:examples} are proved in the text; the proofs contain no computer-assisted step. Theorem~\ref{thm:feasibility} is not new in substance: the same set of exactly implementable laws is characterized in \cite{MOT} with a dominance state or a sequence of them and in \cite{AtFinite} in general, and its conditions~1 and~2 are those of \cite{MOT}. The proof of Theorem~\ref{thm:explicit-additive} gives the ellipsoid step at the level of detail usual for such arguments and relies on the method of \cite{GLS}, used with an approximate oracle as in \cite{Jansen,PR,JLB}. The large-factor circuit reduction at the end of Section~\ref{sec:succinct-zero} is a sketch and is not claimed as proved. Quoted and not proved here: the results of the works discussed under related work, including the NP-completeness of feedback arc set \cite{Karp}. Every proof was checked again, step by step, in separate AI-assisted checks, one for the frontier and feasibility theorems and one for the computational sections. They found no false theorem. The steps they found only sketched, or stated too loosely, are now written out: the exact statement of Theorem~\ref{thm:frontier}, the rank estimate (Lemma~\ref{lem:rank}), the passage from pair informations to the allocations, the shared-digit construction with its key counts (Lemma~\ref{lem:digits}), the seed and repair packets with joint masses (Proposition~\ref{prop:construction}), the rounding estimate and the stopping rule of Theorem~\ref{thm:explicit-additive}. The upper half of Theorem~\ref{thm:frontier} no longer truncates the endpoint bands: two end bands in which all adopters share one label bin keep the seed finite, so no truncation estimate is needed. This construction (Proposition~\ref{prop:construction} and the upper half of Section~\ref{sec:proof-frontier}) was rewritten after the first checks and was then checked again, line by line, in a final separate check, which also rebuilt it in exact arithmetic for three small games (two, three and four actors) with the least equilibrium computed from all-low; the programs of that check are not included. The abstract now states that the algorithm evaluates the program's budget excess at a given budget vector in time polynomial in the length of the table, and the circuit reduction is now limited to designs without public disclosure. Separate programs in exact rational arithmetic tested the proofs on small cases. On 1{,}180 random finite implementations with two or three players, two states and an explicit hidden seed, the necessity conditions of Theorem~\ref{thm:feasibility} and the midpoint constraints held at every serial cutoff, the rank estimate held for every adjacent pair, and the program cost at the averaged array exceeded the actual cost by at most 7.3 bits. The sufficiency construction was built end to end for 13 random targets without a dominance state, with exact least equilibria; a second program, written from the statements alone, found conditions~1--3 to hold for all 600 laws induced by random finite designs and built and confirmed an exact implementation for every one of 914 targets that passed them, including the example of \cite[Supplement~B.2.7]{MOT}, which fails condition~3. For Theorem~\ref{thm:explicit-additive} the closed form of \(\phi\) and the inequality \(S-F\ge M\) were confirmed on all 140{,}616 small integer vectors tested, the subset-lattice arc count \(n3^{n-1}\) for \(n\le10\), and the rounding grid on 8{,}400 paths; a floating-point minimization over cut distributions found the two sides of \eqref{eq:priced-order-proxy} within the proved window on several hundred random orders. For Theorem~\ref{thm:succinct-zero} the game of the reduction was built and its least equilibrium computed exactly on all 4{,}164 loop-free digraphs with two to four vertices: the cost identity, the affirmative design (with the margin \(1/(8N)\) exactly) and, on 123 negative instances with a reduced clock length, the promise design all behaved as stated. The five programs that came with the first draft reproduced their recorded output exactly, apart from line endings. No case contradicted the text. References to Morris, Oyama and Takahashi are to the published article and its supplement. The other works discussed in the text, apart from Farhadi and Chli, are cited only for their main stated results, and we have not checked their proofs. We did not find earlier work that prices the seed entropy or the total correlation of private messages in information design, an earlier uniform program for such costs or an earlier hardness result for zero dependence under incentive constraints.

\textbf{Limits:} Actions are binary, the games are finite and supermodular, and the costs are the seed entropy (or informative bits) and the total correlation of the private messages conditional on the state, not their information about the state or the size of the alphabet; the designs can need very many labels. The constant in Theorem~\ref{thm:frontier} is absolute but large, and the bounds written in the proofs are not optimized. The error of Theorem~\ref{thm:explicit-additive} is for the program region; the actual frontier is within the larger error of Theorem~\ref{thm:frontier}, and the running time is polynomial in the length of the table, which grows exponentially with the number of players. Theorem~\ref{thm:succinct-zero} distinguishes zero from an inverse-polynomial cost; it says nothing about approximation within the error of Theorem~\ref{thm:frontier}. The lower bounds, the polynomial running time, the ellipsoid stopping rule and the negative direction of the reduction rest on the proofs alone: no program solves the convex program, implements the ellipsoid method or tests a lower bound as a statement about all designs. Of the published programs, \texttt{check\_pricing.py} tests the order-selection step for one state and one full cohort only, and \texttt{check\_succinct.py} does not build the signaling game; the separate check programs described above are not included. The checks share the limits of AI-assisted checking, and the results have not yet been peer reviewed.

{\sloppy\textbf{Programs and saved outputs:} The five programs are written in Python~3 and are at \url{https://github.com/tatashbar/uniform-information-frontier-coordination-games}, in the folder \texttt{code}. They use the standard library and exact rational arithmetic; \texttt{check\_pricing.py} encloses natural logarithms in rational intervals. \texttt{check\_midpoint.py} (a few seconds) checks the partial-adoption midpoint, the role-reversal certificate and finite design with its constant-gain control, the shared-bit key count and the order enumeration of one circuit instance. \texttt{check\_chart.py} (under half a minute) checks the four-player chart with two shared-key layouts. \texttt{check\_seed.py} (under half a minute) checks the seed-and-repair example. \texttt{check\_pricing.py} (under a minute) checks the rounded order-pricing routine of Section~\ref{sec:explicit-computation}. \texttt{check\_succinct.py} (a few seconds) checks the constants and graph orders of the reduction of Section~\ref{sec:succinct-zero}. The file \texttt{code/README.md} gives the command of each program and what it does not check; the saved outputs are in \texttt{code/outputs}. The proofs establish the results; the programs check finite instances.\par}

\end{document}